\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[letterpaper,top=1.04in,bottom=1.03in,left=1.13in,right=1.13in,headheight=15pt,headsep=19pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,booktabs,tikz,fancyhdr,array}
\usetikzlibrary{arrows.meta}
\usepackage{microtype}
\usepackage{hyperref}
\definecolor{ink}{HTML}{152E49}
\definecolor{teal}{HTML}{006960}
\definecolor{copper}{HTML}{A34021}
\definecolor{fog}{HTML}{E6F3EF}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdftitle={The exact integer delay under pairwise exclusions},
pdfauthor={Michael J Reale, Ph.D.},
pdfsubject={Quantitative convex geometry and weighted graph orientations}}
\fancypagestyle{firstpage}{\fancyhead{}}
\newtheoremstyle{paper}{8pt}{7pt}{\itshape}{}{\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\len}{\lvert w\rvert}
\newcommand{\para}[1]{\par\smallskip\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textsf{doi}\,\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\,#1}}
\begin{document}
\thispagestyle{firstpage}
\pdfbookmark[1]{Abstract}{abstract}
\noindent{\small\sffamily\bfseries\color{teal}GRAVITERRA \enspace / \enspace QUANTITATIVE CONVEX GEOMETRY}
\par\vspace{12pt}
{\raggedright\fontsize{24.88}{28}\selectfont\bfseries\color{ink}
The exact integer delay\\under pairwise exclusions\par}
\vspace{13pt}
\noindent{\large Michael J Reale, Ph.D.}\par
\smallskip\noindent{\sffamily\color{teal}Graviterra}\par
\vspace{12pt}
\hrule height .5pt
\vspace{11pt}
\noindent\textbf{Abstract.}
How many samples are needed before an empirical distribution can lie in the intersection of several open half-spaces? Suppose each pair of half-spaces excludes all common empirical distributions through a prescribed sample size. We determine the smallest possible sample size for a common point, over all finite simplices and all such families. Write the pairwise limits as \(q_{ij}+1\). The answer is the minimum, over vertex orders, of the total weight of increasing paths, where edge weights multiply and singletons count once. Positive gains may vary arbitrarily within a row. We prove the lower bound by finding one or two rows whose largest hits pay every external edge. A two-row counting argument allows the orientation of the internal edge to be chosen after solving a smaller instance. The equality and its extension to independent prices and demands are formalized in Lean.

\section{The extremal problem}
Let \(I\) be a finite set of rows. Let \(G\) have symmetric integer weights \(q_{ij}\ge0\) with \(q_{ii}=0\). For a finite set \(J\) of probes, a table \(g\in\R^{I\times J}\) assigns gains to the probes. Entries are at most one, with at most one positive entry per column. A word \(w\in\N^J\), where \(0\in\N\), has length \(\len=\sum_s w_s\). We require the following test for every distinct \(i,j\) and every word, including repetitions,
\begin{equation}\label{eq:test}
  \len\le q_{ij}+1 \quad\Longrightarrow\quad
  (gw)_i\le0\ \text{ or }\ (gw)_j\le0 .
\end{equation}
Call such a table legal. A word wins if \(gw>0\) strictly on every row. Let \(M(G)\) be the minimum winning length over all finite legal tables. For a nonempty word the open half-spaces in the abstract are \(g_i p>0\) in the probability simplex on \(J\), evaluated at \(p=w/\len\). Positive row rescaling permits the unit cap, and the tests on single probes imply the sign condition.

For a total order \(f\) on \(I\) define
\begin{equation}\label{eq:order}
  a_i(f)=1+\sum_{j<_f i} q_{ij}a_j(f),\qquad
  P(G)=\min_f\sum_{i\in I}a_i(f).
\end{equation}
Grouping increasing paths by their last edge shows that \(a_i(f)\) counts the paths ending at \(i\), with each path weighted by the product of its edge weights. The singleton contributes one.

\begin{theorem}[Unrestricted integer delay]\label{thm:main}
For every finite weighted graph as above, \(M(G)=P(G)\). A single table with one probe per row attains the minimum and gives score one on every row.
\end{theorem}

\para{Attainment}
In the order \(f\), probe \(j\) gives one on \(j\), zero on earlier rows, and \(-q_{ij}\) on later rows \(i\). A joint win on \(j<_f i\) needs one occurrence of \(j\) and at least \(q_{ij}+1\) of \(i\). This verifies \eqref{eq:test}. The counts \(a_j(f)\) give score one by \eqref{eq:order}. Use a minimizing order.

\para{Why strict inequality matters}
A winning word can have arbitrarily small positive scores. The integrality of the word gives no unit of score that can be set aside in advance. The proof below keeps track of how many positions one can remove from the calculation on each row before its score ceases to be positive. The order is built as these requirements change.

\section{Orders with demands}\label{sec:setup}

Expand a word into positions, one per occurrence. We can regard the positions as new probes since any test on copies combines into a test of the same length on the original probes. For a set \(X\) of available positions let \(P_i=\{s\in X:g_i(s)>0\}\) be the set of \(i\)-hits. Write \(g_i(U)=\sum_{s\in U}g_i(s)\). A set wins on \(i\) if its score is positive, and loses on \(i\) otherwise. A set \(X\) is \emph{reduced} if every nonempty subset wins on at least one row.

The induction will keep a set \(S\subseteq I\) of active rows and a positive integer demand \(D_i\) for each \(i\in S\). In an order of \(S\), put
\begin{equation}\label{eq:price}
 p_i=1+\sum_{k\in S\text{ after }i} q_{ik}p_k.
\end{equation}
This price counts the paths starting at \(i\). The price of one extra unit of demand accounts for its entire effect on later rows. Restricting the order to a subset can only decrease the remaining prices, since it only removes paths.

\begin{theorem}[Demand bound]\label{thm:demand}
Let the table be legal. Suppose that on each active row the total score beats the score of every selection of fewer positions than the demand,
\begin{equation}\label{eq:room}
 g_i(T)<g_i(X)\qquad (i\in S,\ T\subseteq X,\ |T|<D_i).
\end{equation}
Then some order of \(S\) has \(\sum_{i\in S}D_i p_i\le |X|\).
\end{theorem}

With \(S=I\) and all demands one, \eqref{eq:room} is precisely strict victory. Reversing the order changes the starting counts in \eqref{eq:price} into the ending counts in \eqref{eq:order}, by symmetry. Thus Theorem~\ref{thm:demand} proves the missing lower bound in Theorem~\ref{thm:main}.

\para{Normalization and reduction}
We prove Theorem~\ref{thm:demand} by strong induction on \(|X|\), allowing all choices of active rows, demands and legal tables. The empty active set is immediate. For each active row \(i\) there must be at least \(D_i\) positive gains, since otherwise \(T=P_i\) violates \eqref{eq:room}. Divide the row by its \(D_i\)-th largest gain and cap each resulting entry at one. Positive scaling preserves signs, and capping can only lower scores, so all tests remain valid.

After removing the \(D_i-1\) largest original gains, the remaining sum is strictly positive by \eqref{eq:room}. On these remaining entries the transformation is just scaling. Restoring the removed entries, now all one, gives
\begin{equation}\label{eq:unit}
 g_i(X)>D_i-1,\qquad \text{at least \(D_i\) hits have gain one.}
\end{equation}
If the transformed \(X\) is not reduced, delete a nonempty subset losing on every row. The first bound in \eqref{eq:unit} still holds and implies \eqref{eq:room} by the unit cap. Induction finishes this case. We may therefore assume reduction and \eqref{eq:unit} together.

We next find a group of at most two rows which can supply the other rows with additional demands. For a pair, we will keep one row available during the induction if its remaining hits are needed. This postpones the choice between the two possible orientations of the edge.
\section{A source of one or two rows}\label{sec:source}

An \(i\)-hit \(u\) \emph{pays} row \(k\ne i\) if
\[
  g_k(u)+g_k(V)\le 0
  \qquad\text{for every }V\subseteq P_k\text{ with }|V|\le q_{ik}.
\]
This holds automatically when \(q_{ik}=0\). We call \(u\) \emph{full}
on a set of external rows if it pays each of them.

\begin{lemma}[Source]\label{lem:source}
For a legal table, suppose \(X\) is reduced and \(S\) is a nonempty set of rows with
\(P_i\ne\emptyset\) for every \(i\in S\). There exists \(C\subseteq S\)
of size one or two such that each \(i\in C\) has a hit of maximum gain
in \(X\) that is full on \(S\setminus C\).
\end{lemma}

\begin{proof}
For each \(i\in S\) choose a maximum hit \(a_i\in P_i\).
Call \(i\) \emph{strong} if
\(g_j(a_i)+g_j(a_j)\le 0\) for every other \(j\in S\) with \(q_{ij}>0\).
On each such edge \(a_i\) then covers every individual \(j\)-hit.
Draw an arrow \(i\to j\) between distinct rows of \(S\) when \(i\)
is strong and \(a_i\) fails to pay \(j\). A witness to this failure
is a set \(V\subseteq P_j\) with
\[
   |V|\le q_{ij},\qquad g_j(a_i)+g_j(V)>0.
\]
Every witness has at least two members.

\emph{Each row sends at most one arrow.}
For \(i\to j\), take a smallest witness \(V\). The pair test gives
\(g_i(V)\le -g_i(a_i)\). Split \(V\) into two nonempty parts.
By minimality each part loses on \(j\) together with \(a_i\), and
one part \(R_j\) satisfies \(g_i(R_j)\le -g_i(a_i)/2\).
Two arrows from \(i\) to distinct targets \(j,k\) would yield disjoint
parts \(R_j,R_k\). Then \(\{a_i\}\cup R_j\cup R_k\) loses on \(i\)
by addition and on \(j,k\) because the other part adds only nonpositive
scores. No other row has a hit there, contrary to reduction.

\emph{Choose one group of hits per target.}
If \(j\) receives no arrow, put \(T_j=\{a_j\}\). Otherwise choose
\(i\to j\) minimizing \(g_j(a_i)\) over the incoming arrows.
List the \(j\)-hits in decreasing order of gain, with \(a_j\) first.
Let \(T_j\) be the shortest initial segment witnessing this arrow.
Its size is at most \(q_{ij}\) since replacing hits by larger ones
preserves the strict inequality on \(j\). Put \(B_j=\{a_i\}\cup T_j\) and choose
\(v\in T_j\setminus\{a_j\}\). By the pair test and minimality,
\begin{equation}\label{eq:source-margin}
  g_i(B_j)\le 0,\qquad
  0<g_j(B_j)\le g_j(v)\le g_j(a_j).
\end{equation}
Thus either of two distinct hits suffices to account for the entire
winning margin on \(j\).

We claim that the same group works for all incoming arrows,
\begin{equation}\label{eq:source-incoming}
  k\to j\quad\Longrightarrow\quad g_k(a_k)+g_k(T_j)\le 0.
\end{equation}
If \(|T_j|\le q_{kj}\), then \(g_j(a_k)\ge g_j(a_i)\), so \(j\)
wins on \(\{a_k\}\cup T_j\) and the pair test applies.
If \(|T_j|>q_{kj}\), take a witness for \(k\to j\) and replace it
by the same number of largest hits in \(T_j\). Its gain on \(j\)
cannot decrease. Adding \(a_k\) to this smaller selection makes \(j\)
win and hence \(k\) lose by the pair test. The remaining hits of \(T_j\)
can only lower the score on \(k\).

\emph{Select a winner.}
By reduction some row \(j\) wins on \(U=\bigcup_{k\in S}T_k\).
It belongs to \(S\), and its only hits in \(U\) lie in \(T_j\).
If \(T_j=\{a_j\}\), dropping nonpositive terms gives
\(g_j(a_j)+g_j(a_k)>0\) for every other \(k\in S\).
The pair test on each positive edge shows that \(j\) is strong.
An arrow \(j\to k\) would make \(j\) lose on \(\{a_j\}\cup T_k\)
by \eqref{eq:source-incoming}, hence on \(U\). Thus \(C=\{j\}\) works.

Otherwise take \(i\to j\) and \(v\) as in \eqref{eq:source-margin}.
Since \(i\) is strong and sends only one arrow, \(a_i\) pays every
\(k\in S\setminus\{i,j\}\). Fix such a \(k\) with \(q_{jk}>0\).
Dropping nonpositive terms from the winning score on \(U\) gives
\[
  0<g_j(B_j)+g_j(a_k)\le g_j(a_j)+g_j(a_k).
\]
The pair test makes \(k\) lose on \(\{a_j,a_k\}\), so \(a_j\)
covers every individual \(k\)-hit.

Suppose \(a_j\) fails to pay \(k\). Take a smallest \(V\subseteq P_k\)
with \(|V|\le q_{jk}\) and \(g_k(a_j)+g_k(V)>0\).
Then \(|V|\ge 2\), and the pair test gives \(g_j(V)\le -g_j(a_j)\).
By \eqref{eq:source-margin}, both \(i\) and \(j\) lose on \(B_j\cup V\).
Only \(k\) can win there, so reduction forces it to win.
Choose \(w\in V\) and put \(V'=V\setminus\{w\}\).
The two distinct hits \(a_j,v\in B_j\) give
\begin{align*}
  0<g_k(B_j)+g_k(V)
    &\le \bigl(g_k(a_j)+g_k(w)\bigr)+g_k(v)+g_k(V')\\
    &\le g_k(v)+g_k(V').
\end{align*}
The pair test now gives \(g_j(V')\le -g_j(v)\).
By \eqref{eq:source-margin}, \(j\) still loses on \(B_j\cup V'\).
But \(k\) loses too, since \(g_k(a_j)+g_k(V')\le 0\) by minimality.
Every other row loses as before, contradicting reduction.
Thus \(a_j\) also pays all the external rows and \(C=\{i,j\}\) works.
\end{proof}
\begin{lemma}[Transfer of a full payment]\label{lem:transfer}
Let \(X\) be reduced in a legal table and \(R\) a set of external rows. Suppose \(U\subseteq X\) contains an \(i\)-hit full on \(R\), contains no hit on \(R\), and loses on every row other than \(i\). Then every \(i\)-hit \(t\) with \(g_i(t)\ge g_i(U)\) is full on \(R\).
\end{lemma}
\begin{proof}
Otherwise there are \(k\in R\) and \(V\subseteq P_k\) of size at most \(q_{ik}\) with \(g_k(t)+g_k(V)>0\). The pair test gives \(g_i(V)\le-g_i(t)\). Therefore \(U\cup V\) loses on \(i\). It also loses on \(k\) since the full hit pays for \(V\), and all other positions of \(U\) are nonpositive on \(k\). The sets are disjoint, and no other row can gain from adding \(V\). This contradicts reduction.
\end{proof}

Call a hit \emph{unpaid} if it is not full on the specified external rows. Applying Lemma~\ref{lem:transfer} to a singleton shows that every full hit has strictly larger gain than every unpaid hit on its row. In particular, if one maximum hit is full, then all maximum hits on that row are full.
\section{The two-row estimate}\label{sec:pair}

Only full hits are guaranteed to pay the external rows. The next
estimate allows us to discard the unpaid hits on one side of a pair
when counting the excess over the two demands. Which side we may
discard depends on the word.

\begin{lemma}\label{lem:pair}
Let \(X\) be a reduced set of positions in a legal table. Fix distinct
rows \(i,j\), put \(q=q_{ij}\), and take a set \(S\) of external rows
disjoint from the pair. Classify hits as full or unpaid relative to
\(X,S\) throughout. Choose four subsets of \(X\) as follows, where
\(A,B\) are positive integers and \(u,v,z,w\) are nonnegative integers.
\[
\begin{array}{c|cc}
  \text{Row} & \text{Full hits} & \text{Unpaid hits}\\ \hline
  i & F,\quad |F|=A+u & Z,\quad |Z|=z\\
  j & H,\quad |H|=B+v & W,\quad |W|=w
\end{array}
\]
Write \(Y=F\cup Z\cup H\cup W\) and let \(g_k(U)\) denote the score
on row \(k\) from the positions in \(U\). If \(g_i(Y)>A-1\) and
\(g_j(Y)>B-1\), then
\begin{equation}\label{eq:pair-count}
  \frac{u+z}{B}+\frac{v}{A}\ge q
  \qquad\text{or}\qquad
  \frac{u}{B}+\frac{v+w}{A}\ge q.
\end{equation}
\end{lemma}

\begin{proof}
First consider a group of full hits on the pair that contains a full
\(i\)-hit and loses on \(i\). Adding unpaid \(i\)-hits preserves the
loss as long as the total size stays at most \(q+1\). Indeed, the
first added hit to make \(i\) win would leave a score at most its own
gain. The short test would force \(j\) to lose, and no other row has
a hit. Lemma~\ref{lem:transfer} would make the added hit full.

The same argument applies on \(j\). In particular, suppose a single
full \(j\)-hit loses on \(j\) together with \(a\) full \(i\)-hits.
We may replace it by any set of at most \(q+1-a\) unpaid \(j\)-hits
and still lose on \(j\). For a nonempty set, append all but one of
its members, then exchange the full hit for the omitted member,
whose gain is no larger. The empty case is immediate.

Suppose both inequalities in~\eqref{eq:pair-count} fail. Choose a
counterexample minimizing \(A+B\), interchanging the rows so that
\(A\ge B\). If \(A=B=1\), integrality gives
\[
  |F|+|H|+\max(z,w)\le q+1.
\]
One row loses on \(F\cup H\). Add its unpaid hits first, preserving
that loss by the opening argument. The other row's unpaid hits can
only lower the score further. This contradicts the hypotheses, so
\(A>1\).

Set
\[
  a=\left\lfloor u/B\right\rfloor+1,\qquad
  b=\left\lceil v/A\right\rceil,\qquad d=\max(1,b).
\]
Since \(u/B+v/A<q\), we have \(a+b\le q+1\) and \(a\le q\), so
\(a+d\le q+1\). Also
\[
 B(a-1)\le u<Ba,\qquad A(d-1)\le v,\qquad b\le v\le Ab.
\]
In particular \(aB\le A+u\) and \(dB\le B+v\), since \(B\le A\).

We claim that some \(a\) hits from \(F\) and \(d\) from \(H\)
together win on \(i\). Otherwise form \(B\) disjoint groups with
these counts. Each still loses on \(i\) after we add up to
\(m=q+1-a-d\) hits from \(Z\), since \(a\ge1\). Distribute
\(\min(z,mB)\) such hits among the groups. The remaining \(j\)-hits
cannot help \(i\), so the unit cap gives
\[
 g_i(Y)\le A+u-aB+\max(0,z-mB).
\]
This integer upper bound is at most \(A-1\). Indeed \(u<aB\), and
failure of the first inequality in~\eqref{eq:pair-count} gives
\[
  u+z<(q-v/A)B\le(q+1-d)B=(a+m)B.
\]
This contradicts \(g_i(Y)>A-1\) and proves the claim.

Fix such a choice. The short test forces \(j\) to lose. Keep the
\(a\) full \(i\)-hits and take \(b\) full \(j\)-hits together with
\(r=\min(w,q+1-a-b)\) hits from \(W\). If \(b>0\), we keep all
\(d=b\) full \(j\)-hits and extend the loss. If \(b=0\), we use the
replacement argument with the single full \(j\)-hit. Either way
\(j\) loses, so reduction forces \(i\) to win.

Keep a smallest subset of the \(a\) hits that still wins on \(i\)
against these \(j\)-hits. Its size \(a_0\) is positive. Removing one
more hit would make \(i\) lose, so its score is at most one. The
short test still makes \(j\) lose. Deleting this group from \(Y\)
therefore leaves scores strictly above \(A-2\) and \(B-1\). The new
parameters are
\[
 A'=A-1,\quad B'=B,\quad u'=u+1-a_0,\quad
 v'=v-b,\quad z'=z,\quad w'=w-r.
\]
They are admissible since \(1\le a_0\le a\le u+1\) and \(b\le v\).
We continue to classify hits in the original \(X\).

Since \(v\le Ab\),
\[
 \frac{u'+z'}{B'}+\frac{v'}{A'}
 \le \frac{u+z}{B}+\frac vA<q.
\]
If \(r=w\), the second inequality also fails. Otherwise
\(r=q+1-a-b\), and
\[
\begin{aligned}
 u'(A-1)+(v'+w')B
 &= uA+(v+w)B-qB\\
 &\quad+B(a-1)-u-(a_0-1)(A-1)\\
 &<q(A-1)B
\end{aligned}
\]
by the original second failure and \(B(a-1)\le u\). Thus both
failures persist with smaller \(A+B\), contradicting minimality.
\end{proof}
\section{Restoring a row after solving the smaller problem}\label{sec:restore}

We finish the induction in Theorem~\ref{thm:demand}. Assume the normalized and reduced case of Section~\ref{sec:setup}. Take \(C\) from Lemma~\ref{lem:source} and put \(R=S\setminus C\). For each \(i\in C\), let \(F_i\) be all \(i\)-hits full on \(R\). By \eqref{eq:unit} and Lemma~\ref{lem:transfer}, \(|F_i|\ge D_i\).

\para{Paying the external rows}
Choose \(E_i\subseteq F_i\) for \(i\in C\). Remove all these chosen hits and possibly other hits belonging to \(C\), leaving positions \(Y\). For \(k\in R\) we can impose the new demand
\begin{equation}\label{eq:outer}
 L_k=D_k+\sum_{i\in C}|E_i|q_{ik}.
\end{equation}
Indeed, take \(T\subseteq Y\) with \(|T|<L_k\). Ignore its nonpositive entries on \(k\). Assign at most \(D_k-1\) remaining hits to the original allowance, then partition the others into groups of at most \(q_{ik}\) for the respective removed hits from \(E_i\). Each chosen hit pays for its group. Every other removed position is nonpositive on \(k\). Consequently
\[
 g_k(T)+g_k(X\setminus Y)\le D_k-1<g_k(X).
\]
This is \eqref{eq:room} on \(Y\) with demand \(L_k\).

\para{A single source}
If \(C=\{i\}\), remove exactly \(D_i\) full hits from \(i\). Apply induction to \(R\) and \(Y\) with demands~\eqref{eq:outer}. Prepend \(i\) to the resulting order. The old prices stay unchanged and the new cost is
\[
 D_i\Bigl(1+\sum_{k\in R}q_{ik}p_k\Bigr)+\sum_{k\in R}D_kp_k
 = D_i+\sum_{k\in R}L_kp_k\le D_i+|Y|=|X|.
\]

\para{A pair of sources}
Write \(C=\{i,j\}\), \(A=D_i\), \(B=D_j\), \(q=q_{ij}\), \(F=F_i\) and \(H=F_j\).
Choose \(Z\subseteq P_i\setminus F\) of minimum size with
\begin{equation}\label{eq:tail}
 g_i(F)+g_i(Z)+g_i(P_j)>A-1.
\end{equation}
All remaining \(i\)-hits together suffice by \eqref{eq:unit}, since all omitted terms are nonpositive. Choose \(W\subseteq P_j\setminus H\) in the same way with the roles reversed. Replacing \(P_j\) by \(H\cup W\) in \eqref{eq:tail} can only improve the score on \(i\), and likewise on \(j\). Thus Lemma~\ref{lem:pair} applies.

After interchanging \(i,j\) if necessary, put \(a=|F|\), \(b=|H|\), \(t=|Z|\). The first alternative in \eqref{eq:pair-count} now reads
\begin{equation}\label{eq:credit}
 a\ge A,\qquad b\ge B,\qquad
 \frac{a+t-A}{B}+\frac{b-B}{A}\ge q .
\end{equation}
Delete \(F\) and all of \(P_j\), leaving \(Y=X\setminus(F\cup P_j)\). The removed positions include all \(a+b\) full hits. On \(R\) impose \(L_k=D_k+a q_{ik}+b q_{jk}\).

If \(t>0\), keep \(i\) active with demand \(t\). For any \(T\subseteq Y\) of size less than \(t\), the positive part of \(T\) on \(i\) cannot satisfy \eqref{eq:tail} in place of \(Z\). Thus
\[
 g_i(T)+g_i(F)+g_i(P_j)\le A-1<g_i(X),
\]
which proves \eqref{eq:room} on that row. If \(t=0\), keep only \(R\) active.

\para{The choice of orientation}
Apply induction on \(Y\), which is strictly smaller than \(X\). Denote the resulting prices on \(R\) by \(p_k\), and set
\[
 \alpha=1+\sum_{k\in R}q_{ik}p_k,\qquad
 \beta=1+\sum_{k\in R}q_{jk}p_k.
\]
If \(i\) is active, write \(x\) for its price in this order. Otherwise temporarily prepend \(i\) and put \(x=\alpha\). In both cases \(x\le\alpha\). The cost available for the original order satisfies
\begin{equation}\label{eq:available}
 \sum_{k\in R}D_kp_k+a\alpha+b\beta+t x
 =a+b+\sum_{k\in R}L_kp_k+t x
 \le a+b+|Y|\le |X|.
\end{equation}
To bound the cost of the pair, multiply \eqref{eq:credit} by \(\min(Bx,A\beta)\) and use nonnegativity of both numerators. This gives
\[
 q\min(Bx,A\beta)\le(a+t-A)x+(b-B)\beta.
\]

If \(Bx\le A\beta\), prepend \(j\), keeping \(i\) in its current place. The two prices cost
\[
 Ax+B(\beta+qx)\le (a+t)x+b\beta\le a\alpha+b\beta+t x .
\]
If \(A\beta\le Bx\), restrict the order to \(R\) and put \(i,j\) in front, in that order. The prices on \(R\) can only decrease. The two new prices cost at most
\[
 A(\alpha+q\beta)+B\beta
 \le A\alpha+(a+t-A)x+b\beta
 \le a\alpha+b\beta+t x ,
\]
where the last step uses \(a\ge A\) and \(x\le\alpha\).
In either case \eqref{eq:available} proves the desired bound. This completes the induction and proves Theorems~\ref{thm:demand} and~\ref{thm:main}.\hfill\(\square\)
\section{Independent prices and demands}

We can also give a different cost to each row's hits. A single order need not minimize every coordinate. The next result chooses an order for each specified price vector.

\begin{corollary}\label{cor:priced}
Fix nonnegative integer prices \(c_i\) and positive integer demands \(D_i\). In a word on a legal table let \(N_i\) count occurrences scoring positively on \(i\). If \((gw)_i>D_i-1\) for every \(i\), some order \(f\) satisfies
\[
 \sum_i c_i x_i(f)\le\sum_i c_i N_i,
 \qquad x_i(f)=D_i+\sum_{j<_f i}q_{ij}x_j(f).
\]
\end{corollary}
\begin{proof}
We give the reduction to Theorem~\ref{thm:main} since it explains why arbitrary prices enter even for a question about word length.

First take every \(D_i=1\). Put \(S=\sum_i c_iN_i\), \(T=S+1\), and suppose every order costs at least \(T\). Choose an integer \(K\ge T\) with \(K>\len+1\). Add one vertex \(v\) with weights \(q_{iv}=Kc_i\). On row \(v\), give an old probe hitting \(i\) the score \(-Kc_i\), and every old probe hitting no row the score zero. Add a probe giving one on \(v\) and zero elsewhere. A joint win on \(i,v\) needs an old \(i\)-hit and more than \(Kc_i\) new probes. Old tests persist on deleting the new probes. The enlarged table is legal, and the old word with \(1+KS\) copies of the new probe wins in length less than \(KT\).

Every order on the enlarged graph costs at least \(KT\) in total paths. If \(v\) follows all positive-price vertices, its count alone is at least \(K\) times the priced cost on the restricted order. If \(v\) precedes all of them, reverse the order, which preserves total path weight by symmetry. Otherwise a two-edge path through \(v\) contributes at least \(K^2\). This contradicts Theorem~\ref{thm:main}.

Now let \(D_i\) be arbitrary. Again suppose every order costs at least \(T=S+1\). Add a vertex \(u\) of price \(T\) with weights \(D_i-1\) to the old vertices. Old probes give zero on \(u\). A new probe gives one on \(u\) and \(-(D_i-1)\) on \(i\). A joint win on \(u,i\) needs a new probe and at least \(D_i\) old probes, by the unit cap. Old tests persist since deleting new probes cannot hurt the old rows. Using the new probe once produces an ordinary strict win of hit cost \(T+S<2T\).

If \(u\) precedes all its positive-weight neighbors, its count one supplies the required increments to the old demands. The price of the old counts is at least \(T\), in addition to \(T\) for \(u\). Otherwise \(u\) has count at least two and costs at least \(2T\) by itself. This contradicts the unit-demand case.
\end{proof}
\section{The constant-weight case in context}

For the complete graph on \(m\ge2\) vertices with every edge of weight \(h-1\), \(h\ge2\), consecutive counts in \eqref{eq:order} differ by \(h-1\) times the earlier count. Thus
\[
 M(G)=1+h+\cdots+h^{m-1}.
\]
\begin{center}
\begin{minipage}[c]{.40\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  pt/.style={circle,fill=fog,draw=teal,line width=.7pt,minimum size=7.5mm,inner sep=1pt,font=\small\sffamily\bfseries,text=ink},
  route/.style={-{Stealth[length=2.4mm]},color=ink,line width=.9pt},
  wt/.style={font=\small\sffamily\bfseries,text=copper,fill=white,inner sep=2pt}]
\node[pt] (a) at (0,0) {A};
\node[pt] (b) at (2,1.35) {B};
\node[pt] (c) at (4,0) {C};
\draw[route] (a) -- node[wt,midway]{2} (b);
\draw[route] (b) -- node[wt,midway]{2} (c);
\draw[route] (a) -- node[wt,midway]{2} (c);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.56\linewidth}
\small\textbf{\color{ink}Three rows, tests through length three.}
For \(h=m=3\), the three singletons contribute \(3\), the edges \(6\), and the path through B another \(4\). The ending counts are \(1,3,9\). Every order costs \(13\).
\end{minipage}
\end{center}
Two earlier problems give context for this specialization.

\para{A triangular game}
Hansen, Ibsen-Jensen and Miltersen \cite[Lemma~17]{hansen} analyze a matrix \(B(z)\) with diagonal one, \(z\) above the diagonal and zero below. Transposing our attaining table and reversing both index orders gives \(hB(1-1/h)-(h-1)\one\one^{\mathsf T}\). Their geometric strategy agrees with the normalized counts in reverse order. Theorem~\ref{thm:main} quantifies over every admissible table and every finite number of probes.

\para{A matching threshold}
For \(N=h+\cdots+h^{m-1}\), Gyárfás \cite[Conjecture~5]{workshop} asked whether every \(m\)-coloring of the \(h\)-subsets of an \(N\)-set has a perfect matching omitting a color. Gyárfás and Sárközy \cite[p.~2]{gs} list this assertion among proved cases. The implication for our special case is direct. Pad a putative winning word of length at most \(N\) to \(N\) positions with zeros. Color each \(h\)-set by the unique row on which it wins, choosing any color if none wins. A perfect matching missing color \(i\) would partition the word into groups losing on \(i\), contradicting the positive total. Our proof uses the additive structure of the scores. It does not establish a matching result for unrestricted colorings, and we make no priority claim for the numerical threshold.
\clearpage
\section{Formal verification}

In \texttt{DelayEquality.lean} the main theorem equates two natural-number minima. The proof uses the namespace \texttt{Replication.GraphMargin}. The module also constructs an attaining table and compares it to every finite legal table, including tables whose probe types lie in another universe. The latter statement gives attainment independently of any convention for an empty infimum.

\begin{center}\small
\begin{tabular}{@{}p{.39\linewidth}p{.56\linewidth}@{}}
\toprule
Argument & Lean declaration\\
\midrule
Normalization and induction & \texttt{normalize}, \texttt{room\_induct}\\
Source and transfer & \texttt{Minimal.source}, \texttt{Minimal.transfer\_full}\\
Two-row estimate & \texttt{Minimal.Pool.alternative}\\
Residual demands & \texttt{Minimal.extract}, \texttt{Minimal.supply}\\
Choice of orientation & \texttt{Price.pair}, \texttt{Price.both}\\
Demand bound & \texttt{Minimal.room\_price}\\
Universal lower bound & \texttt{unrestricted\_order\_lower}\\
Priced extension & \texttt{unrestricted\_priced\_lower}\\
Attainment and equality & \texttt{unrestricted\_delay}, \texttt{integerDelay\_eq\_pathMinimum}\\
\bottomrule
\end{tabular}
\end{center}

In Lean the order is represented during induction by its prices. Each price is one plus the weighted sum over vertices of no larger price. A positive edge rules out equal prices at its ends. Ordering by decreasing price, with arbitrary tie-breaking, therefore gives \eqref{eq:price}. The final order for \eqref{eq:order} is the reverse.

A fresh local build and separate \texttt{leanchecker} replay covered all 32 project modules in the dependency closure under Lean 4.28.0, using the pinned Mathlib cache. The 90 distinct axiom reports used only propositional extensionality, classical choice and quotient soundness, or no axioms. The accompanying archive contains the sources, hashes and replay records. Kernel replay checks the formal declarations. Historical context, priority and the correspondence between this exposition and the formal statements require separate review.

\para{Disclosure}
Michael J Reale directed the research at Graviterra. ChatGPT Astra and OpenAI Codex GPT-6 are AI systems. They contributed to the mathematical arguments, Lean formalization, literature checks and writing. Codex GPT-6 also assisted with editing and typesetting. These checks do not constitute independent human peer review.
\pdfbookmark[1]{References}{references}

\end{document}